\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Kempe chains in near-diameter graphs in four dimensions},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\abs}[1]{\lvert#1\rvert}
\DeclareMathOperator{\diam}{diam}

\begin{document}
\title[Kempe chains in near-diameter graphs]{Kempe chains in near-diameter graphs\\ in four dimensions}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 29, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematics, proofs and \LaTeX{} source under the contributor's supervision.
OpenAI Codex obtained the constructions and the condition for critical graphs.
Anthropic's Claude determined the sharp bound $n+3$, wrote the first draft and began the Lean verification.
Codex revised the proofs, determined the two costs in the first example and the sharp bound when the universal vertex changes color in the second, derived the obstruction for exact diameters and formalized both lower bounds in Proposition~\ref{prop:recolor}.
Both systems checked the literature.
The paper has not been independently refereed.}

\begin{abstract}
    Join two points of a set of diameter one in $\R^4$ when their distance is at least $\ell$.
    Suppose a vertex $v$ has degree five and its neighbors have distinct colors in a $5$-coloring of the graph minus $v$.
    We realize all ten Kempe connections between these neighbors in two ways, inside bodies of constant width one containing no four points at mutual distances at least $0.95$.
    In the first example each pair has $k$ internally disjoint alternating paths of exact diameters, for any even $k\ge6$.
    The minimum number of Kempe changes needed to free a color for $v$ is two.
    The nearest coloring that extends to $v$ differs from the given one at $k+1$ vertices.
    In the second example every two color classes induce a connected graph, so Kempe changes only rename the colors.
    For each odd $n\ge11$ and $\ell$ sufficiently close to one from below, the minimum distance to an extendible coloring is $n+3$ on $4n+1$ vertices.
    If the unique vertex adjacent to all others must change color, this minimum rises to $(3n+7)/2$.
    We prove that in every realization of this second graph at least $n+1$ edges are shorter than the diameter.
    The two graphs have chromatic numbers three and four, respectively.
\end{abstract}

\maketitle

\section{Introduction}

For a set $Y\subset\R^4$ and $\ell>0$ let $G_\ell(Y)$ be the graph on $Y$ in which two points are adjacent if their distance is at least $\ell$.
When $\diam Y=1$, the graph $G_1(Y)$ is the \emph{diameter graph} of $Y$.
A $k$-coloring is a proper coloring from a palette of $k$ colors, some of which may be unused.
The distance between two colorings of the same graph is the number of vertices on which they differ.
We call a coloring of $G-v$ \emph{extendible} if we can assign a color from the same palette to $v$.

A set $K$ of diameter one can be divided into at most five parts of smaller diameter if and only if $G_\ell(K)$ is $5$-colorable for some $0<\ell<1$.
Indeed, one may take $\ell$ larger than the maximum diameter of the parts, and conversely each color class has diameter at most $\ell$.
If $K$ needs at least six parts, the de Bruijn--Erd\H{o}s theorem therefore gives, for each $0<\ell<1$, a finite $X\subset K$ such that $G_\ell(X)$ is not $5$-colorable.
Choose $X$ minimal under inclusion.
Then every vertex of $G=G_\ell(X)$ has degree at least five.
Suppose that some vertex $v$ has degree exactly five, and take any $5$-coloring of $G-v$.
The neighbors $y_1,\dots,y_5$ of $v$ have five different colors, and for each of the ten pairs $y_i,y_j$ there is a path from $y_i$ to $y_j$ on which their two colors alternate.
Otherwise a \emph{Kempe change}, exchanging the two colors in the component of $y_i$ in the subgraph induced by these colors, would free a color for $v$.
The ten paths are edge-disjoint since each edge determines its color pair.
No neighbor of $v$ is internal to any path.
Together with the five edges at $v$ they give a strong immersion of $K_6$.

Can such a configuration be excluded by geometry?
Route~R5 on the public research map of the four-dimensional Borsuk problem \cite{ProofAtlas} asks about a clustered strong immersion in a body of constant width with no $K_4$ at a lower threshold.
We isolate the ten connections in \emph{one} coloring.
The examples below test this condition and two strengthenings of it.
They do not address all the hypotheses of the proposed route.
In particular, both examples admit a $4$-coloring of the whole graph.

The first example concerns exact diameters.

\begin{theorem}\label{thm:exact}
    Let $2\sqrt2/3<\lambda<1$.
    There are a body $K\subset\R^4$ of constant width one and a number $\lambda<\ell_0<1$ such that $G_\lambda(K)$ contains no $K_4$ and the following holds.
    For each even $k\ge6$ and each $\ell\in(\ell_0,1)$ there is a set $X\subset K$ of $6+20k$ points with a vertex $v$ of degree five in $G=G_\ell(X)$ such that
    \begin{enumerate}
        \item[\textup{(i)}] there is a $5$-coloring of $G-v$ in which the neighbors $y_1,\dots,y_5$ of $v$ have five different colors, and each pair $y_i,y_j$ is joined by $k$ paths of length three whose colors alternate between those of $y_i$ and $y_j$;
        \item[\textup{(ii)}] the $10k$ paths have disjoint interiors, and all their edges and the edges $vy_i$ have length exactly one;
        \item[\textup{(iii)}] choosing one path for each pair and the vertex $v$, we get $26$ points on which both $G_1(X)$ and $G$ induce a subdivision of $K_6$;
        \item[\textup{(iv)}] all vertices other than $v$ have degree at least $k$, and $G$ has no triangles and chromatic number three.
    \end{enumerate}
    The coloring in \textup{(i)} can be chosen so that the minimum number of Kempe changes needed to reach an extendible coloring is two and the minimum distance to an extendible coloring is $k+1$.
    Both minima are the same if we keep only the edges of length one.
\end{theorem}

The points $v,y_1,\dots,y_5$ can be chosen independently of $\ell$ and $k$.
Thus the number of vertices that must change color can grow without bound even when two Kempe changes suffice.
In our second example no sequence of Kempe changes frees a color for $v$.
We call a coloring \emph{frozen} if every pair of color classes induces a connected graph \cite{BoHeLeNa2025}.
In such a coloring a Kempe change just exchanges two color names.

\begin{theorem}\label{thm:near}
    For each odd $n\ge11$ there is a body $K_n\subset\R^4$ of constant width one, such that $G_{0.95}(K_n)$ contains no $K_4$ and the following holds.
    For each $\ell$ with
    $$
        \sqrt{1-\frac1{100n^2}}\le\ell<1
    $$
    there is a set $X\subset K_n$ of $4n+2$ points such that $G=G_\ell(X)$ has chromatic number four, a vertex $p$ adjacent to all others and exactly one vertex $v$ of degree five.
    The graph $H=G-v$ has a $5$-coloring $c$ with the following properties.
    \begin{enumerate}
        \item[\textup{(i)}] The coloring $c$ is frozen and the five neighbors of $v$ have different colors.
        Hence Kempe changes lead from $c$ exactly to the $120$ colorings obtained by renaming the colors, and none of these extends to $v$.
        \item[\textup{(ii)}] If a $5$-coloring of $H$ is not a renaming of $c$, then it differs from every renaming of $c$ at no fewer than $n+3$ vertices even when $p$ is omitted from the count.
        In particular this applies to every $5$-coloring of $G$.
        \item[\textup{(iii)}] Among $5$-colorings of $G$, the minimum number of vertices of $H$ whose color differs from $c$ is $n+3$ if $p$ keeps its color and $(3n+7)/2$ if $p$ changes color.
    \end{enumerate}
    For each $\lambda>2\sqrt2/3$ the number $0.95$ can be replaced by $\lambda$ if $n$ is large enough.
\end{theorem}

In this construction all edges at $p$ are diameters and all other edges are shorter.
The next result shows why we allow shorter edges elsewhere.
A realization of an abstract graph here means an assignment of distinct points of a set of diameter one in $\R^4$ to its vertices.
In particular every pair of points is at distance at most one, and we impose no further condition on nonedges.

\begin{theorem}\label{thm:obstruction}
    Let $H$ be the graph constructed in Theorem~\textup{\ref{thm:near}} after deletion of $v$.
    In every realization of $H$ at least $n+1$ of its edges have length less than one.
    If all edges at $p$ have length one, at least $4n+2$ edges have length less than one.

    Moreover, if a finite diameter graph in $\R^4$ has a frozen $5$-coloring using all five colors and one color class is a singleton, then the graph is $K_5$.
\end{theorem}

The obstruction comes from the edge bound of Kupavskii \cite[Theorem~2]{Ku2014} on a three-dimensional sphere.
It leaves open the case of frozen colorings with no singleton class.

A vertex of degree five in a critical graph gives more than ten paths.
In Section~\ref{sec:critical} we show that for each pair there is a set $U$ containing the three other color classes such that every vertex of the path, and also $v$, completes a $4$-critical graph with vertices of $U$.
The graph of Theorem~\ref{thm:near} satisfies this stronger condition for six of the ten pairs simultaneously, and cannot satisfy it for the other four (Proposition~\ref{prop:wheels}).

The graph $H-p$ in Theorem~\ref{thm:near} is the direct product $C_n\times K_4$.
For background on product colorings see \cite{GrLo1974}.
Mohar \cite[proof of Proposition~2.1(b)]{Mo2006Kempe} used the coloring by the second coordinate of $K_l\times K_k$, $3\le l<k$, to obtain a frozen coloring.
His case $l=3$ gives $C_3\times K_k$ for $k>3$.
In Section~\ref{sec:recolor} we compute the minimum distance from the colorings by the second coordinate to the other colorings for every odd cycle and every $k\ge3$.
In the geometric example this minimum is attained by a coloring that extends to $v$.

Righi \cite{Ri2026Kempe} constructed a planar triangulation with a vertex $v$ of degree five for which a $4$-coloring of the graph minus $v$ cannot be made extendible by Kempe changes.
In his example the changes reach twenty colorings up to renaming, whereas in Theorem~\ref{thm:near} they reach just one.
The earlier paper \cite{Bo2026} concerns partitions of the common neighborhood of two fixed points.
Here we prescribe paths among five neighbors of one vertex and study extensions of a coloring.

\section{Bodies of constant width}

Both constructions give points in a ball of radius slightly larger than $1/\sqrt3$.
They are completed to a body of constant width in the same way.

\begin{lemma}\label{lem:complete}
    Let $1/2\le R<1$ and let $Y\subset\R^4$ be a set of diameter at most one contained in a closed ball $B(o,R)$.
    Then $Y$ is contained in a body $K\subset B(o,R)$ of constant width one, and $G_\lambda(K)$ contains no $K_4$ if $3\lambda^2>8R^2$.
\end{lemma}

\begin{proof}
    Decrease $R$ if necessary to the smallest radius at least $1/2$ for which $Y\subset B(o,R)$.
    The set $Y\cup B(o,1-R)$ has diameter at most one, since $R+(1-R)=1$ and $2(1-R)\le1$.
    Its closed convex hull has diameter exactly one.
    Indeed, for $R=1/2$ it contains a ball of diameter one, and for $R>1/2$ the closure of $Y$ contains a point at distance $R$ from $o$ with an opposite point in $B(o,1-R)$.
    By the theorems of P\'al and Meissner \cite[Theorems~7.2.1--7.2.2]{MaMoOl2019} this convex body lies in a body $K$ of constant width one.
    If $x\in K$ and $x\ne o$, then the point of $B(o,1-R)$ opposite to $x$ has distance $\abs{x-o}+1-R$ from $x$, so $\abs{x-o}\le R$.

    Let $x_1,\dots,x_4\in K$ have mutual distances at least $\lambda$ and let $\bar x$ be their mean.
    Then
    $$
        6\lambda^2\le\sum_{i<j}\abs{x_i-x_j}^2=4\sum_{i=1}^4\abs{x_i-\bar x}^2\le4\sum_{i=1}^4\abs{x_i-o}^2\le16R^2,
    $$
    which is impossible if $3\lambda^2>8R^2$.
\end{proof}

For $R$ close to $1/\sqrt3$ the condition on $\lambda$ approaches $\lambda>2\sqrt2/3$.

\section{Paths of exact diameters}

We prove Theorem~\ref{thm:exact}.
In a union of ten equilateral triangles with a common vertex we split this vertex into five points, so that each triangle becomes a path of length three.
The endpoints have to be separated without creating new diameters.
For this we use five points for which all triangles are acute.

\subsection{The branch vertices}
Fix a unit vector $v\in\R^4$.
In $v^\perp\cong\R^3$ let $w_1,w_2,w_3$ be the vertices of an equilateral triangle on the unit circle centered at $0$, and let $w_4,w_5$ be the two vectors of length $\sqrt3/2$ perpendicular to its plane.
The squared distances are $3$ for $\{w_4,w_5\}$ and the pairs of $w_1,w_2,w_3$, and $7/4$ for the remaining pairs.
Since $3<2\cdot 7/4$, every triangle with vertices in $\{w_1,\dots,w_5\}$ is acute.
For $i<j$ put $u_{ij}=(w_j-w_i)/\abs{w_j-w_i}$.
Then
\begin{equation}\label{eq:acute}
    u_{ij}\cdot w_i<u_{ij}\cdot w_h<u_{ij}\cdot w_j\qquad(h\ne i,j).
\end{equation}
In particular the pair $\{i,j\}$ is determined by the line spanned by $u_{ij}$, so the ten lines are different.
For small $\tau>0$ let
$$
    y_i=\bigl(1-\sqrt{1-\tau^2\abs{w_i}^2}\bigr)v+\tau w_i .
$$
Then $\abs{y_i-v}=1$ and $y_i=\tau w_i+O(\tau^2)$.

\subsection{The paths for one pair}
Fix $i<j$ and put
$$
    m=\frac{y_i+y_j}2,\qquad d=\abs{y_j-y_i},\qquad u=\frac{y_j-y_i}d,\qquad e=\frac{v-m}{\abs{v-m}} .
$$
Since $\abs{v-y_i}=\abs{v-y_j}$, we have $u\perp e$.
For small $s\ge0$ and a unit vector $z\perp u,e$ let
$$
    a_s=\sqrt{\tfrac14-s^2},\qquad b_s=\sqrt{1-s^2-(a_s+d/2)^2},
$$
$$
    P(s,z)=m+b_se+a_su+sz,\qquad Q(s,z)=m+b_se-a_su+sz .
$$
By orthogonality,
\begin{equation}\label{eq:path}
    \begin{aligned}
        \abs{y_i-P(s,z)}&=\abs{y_j-Q(s,z)}=1,\\
        \abs{y_j-P(s,z)}^2&=\abs{y_i-Q(s,z)}^2=1-2a_sd,\\
        \abs{P(s,z)-Q(s,z')}^2&=1-2s^2(1+z\cdot z').
    \end{aligned}
\end{equation}
In particular $y_i,P(s,z),Q(s,-z),y_j$ is a path of three edges of length one.
For different scales we have
$$
    b_s^2=\tfrac34-\tfrac{d^2}4-da_s,\qquad \abs{b_s-b_t}=\frac{d\,\abs{a_s-a_t}}{b_s+b_t}\le\abs{a_s-a_t}
$$
if $\tau$ and the scales are small.
Because $a_s^2+s^2=a_t^2+t^2=1/4$, this gives
\begin{equation}\label{eq:scales}
    \begin{aligned}
        \abs{P(s,z)-Q(t,z')}^2&\le(a_s+a_t)^2+(s+t)^2+(b_s-b_t)^2\\
        &=1-(a_s-a_t)^2-(s-t)^2+(b_s-b_t)^2\le1 .
    \end{aligned}
\end{equation}

\subsection{The remaining distances}
We write $P_{ij}(s,z)$ and $Q_{ij}(s,z)$ to indicate the pair.
Consider first $s=0$.
As $\tau\to0$, the points $y_h$ tend to $0$ and
$$
    P_{ij}(0,z)\to\tfrac{\sqrt3}2v+\tfrac12u_{ij},\qquad Q_{ij}(0,z)\to\tfrac{\sqrt3}2v-\tfrac12u_{ij}.
$$
The limits for different pairs have distances smaller than one, because the vectors $\pm u_{ij}$ of different pairs are neither equal nor opposite.
These distances are also positive.
The limits have distance smaller than one from $v$.
The distances from the points $y_h$ tend to one, and here the first order term decides.
Since $u=u_{ij}+O(\tau)$ and $e=v+O(\tau)$, for $h\ne i$ we have
$$
    \abs{P_{ij}(0,z)-y_h}^2-\abs{P_{ij}(0,z)-y_i}^2=-\tau\,u_{ij}\cdot(w_h-w_i)+O(\tau^2),
$$
which is negative for small $\tau$ by \eqref{eq:acute}.
Likewise $\abs{Q_{ij}(0,z)-y_h}<1$ for $h\ne j$.

Fix $\tau$ so small that all these inequalities hold.
By continuity there are $s_0>0$ and $\delta<1$ such that for all scales in $[0,s_0]$ every distance between two of the points considered is at most $\delta$, except for the distances $\abs{v-y_i}$, $\abs{y_i-P_{ij}}$, $\abs{y_j-Q_{ij}}$ and $\abs{P_{ij}-Q_{ij}}$.
The exceptional ones are at most one by \eqref{eq:path} and \eqref{eq:scales}.
Let $Y$ consist of $v,y_1,\dots,y_5$ and all points $P_{ij}(s,z),Q_{ij}(s,z)$ with $0\le s\le s_0$.
It has diameter one.
As $\tau,s_0\to0$, the set $Y$ approaches the points $v$, $0$ and $\frac{\sqrt3}2v\pm\frac12u_{ij}$, which lie in the ball with center $v/\sqrt3$ and radius $1/\sqrt3$.
Choose $R$ with $1/\sqrt3<R<\lambda\sqrt{3/8}$ and then $\tau,s_0$ so small that $Y\subset B(v/\sqrt3,R)$.
Lemma~\ref{lem:complete} gives the body $K$.

\subsection{The graph}
Let $k\ge6$ be even and let $z_0,\dots,z_{k-1}$ be the vertices of a regular $k$-gon on the unit circle in the plane orthogonal to $u,e$, chosen for each pair separately.
Put $L_k=3+\cos(2\pi/k)$, so that $7/2\le L_k<4$, and
$$
    s=\sqrt{(1-\ell^2)/L_k} .
$$
We choose $\max\{\lambda,\delta\}<\ell_0<1$ so that $1-\ell_0^2<\frac72s_0^2$.
Then $0<s<s_0$ for $\ell_0<\ell<1$.
Let $X$ consist of $v,y_1,\dots,y_5$ and of the points $P_{ij,r}=P_{ij}(s,z_r)$ and $Q_{ij,r}=Q_{ij}(s,z_r)$ for $i<j$ and $0\le r<k$.
By the distinct limits for different pairs and the positive scale within each pair, these are $6+20k$ different points.
By \eqref{eq:path},
$$
    1-\abs{P_{ij,r}-Q_{ij,t}}^2=2s^2\bigl(1+\cos(2\pi(r-t)/k)\bigr).
$$
For $r=t$ this equals $4s^2>L_ks^2=1-\ell^2$, and for $r\ne t$ it is at most $2(1+\cos(2\pi/k))s^2<L_ks^2$.
Therefore the edges of $G=G_\ell(X)$ are exactly $vy_i$, $y_iP_{ij,r}$, $y_jQ_{ij,r}$ and $P_{ij,r}Q_{ij,t}$ with $r\ne t$.
The degrees are $5$ for $v$, $1+4k$ for $y_i$ and $k$ for the other vertices.

Give color $i$ to $y_i$ and to all $Q_{ij,r}$, and color $j$ to all $P_{ij,r}$, where $i<j$.
This is a $5$-coloring of $G-v$, and
$$
    y_i,\quad P_{ij,r},\quad Q_{ij,r+k/2},\quad y_j\qquad(0\le r<k)
$$
with indices modulo $k$ are paths with colors $i,j,i,j$ and edges of length one.
This proves (i) and (ii), and (iii) follows from the list of edges.
For (iv), color all $y_i$ with $1$, the points $v$ and $P_{ij,r}$ with $2$, and the points $Q_{ij,r}$ with $3$.
The list of edges shows that there is no triangle, and $v,y_i,P_{ij,r},Q_{ij,r+k/2},y_j$ is a cycle of length five.
The same description of $G_1(X)$ holds with the edges $P_{ij,r}Q_{ij,t}$ restricted to $t=r+k/2$ modulo $k$.

\subsection{Two changes and their cost}
We work with the given coloring after deletion of $v$, in either $G$ or $G_1(X)$.
One Kempe change cannot free a color for $v$ since the neighbors of $v$ of the two chosen colors lie in the same component.
First exchange colors $1$ and $2$ in the component of $y_1$.
It consists of $y_1,y_2$ and all $P_{12,r},Q_{12,r}$.
Now the component of $y_1$ in colors $2,3$ consists of $y_1$ and all $P_{13,r}$, since their other neighbors have color $1$.
Exchanging $2$ and $3$ there gives $y_1$ and $y_3$ the same color.

To measure the distance to an extendible coloring, observe that some $y_i$ must change to a color $j\ne i$.
It has $k$ neighbors of color $j$ in the original coloring, all joined to it by diameters.
They must all change too.
Conversely, give all $P_{12,r}$ color $3$ and change $y_1$ to color $2$.
This frees color $1$ for $v$ at a cost of $k+1$ vertices, proving Theorem~\ref{thm:exact}.

\section{Realizing a frozen coloring}\label{sec:points}

In this section we construct the set $X$ of Theorem~\ref{thm:near}.
Near each vertex of a regular $n$-gon we place four points, and we add a point at distance one from all of them.
The parameters are chosen so that two of the four types at neighboring positions are adjacent exactly when the types are different.

Let $n\ge11$ be odd and let
$$
    r=\frac1{2\cos(\pi/(2n))},\qquad h=\sqrt{1-r^2},\qquad R=\frac1{2h},\qquad \theta=\pi-\frac\pi n .
$$
The inequality $\cos x\ge1-x^2/2$ gives $1/2<r<0.506$, hence $h>0.8621$ and $R<0.58$.
For $i\in\Z/n$ let $e_i=(\cos i\theta,\sin i\theta)$ and let $e_i^\perp$ be $e_i$ rotated by $\pi/2$.
Since $(n-1)/2$ and $n$ are coprime, the $e_i$ are the vertices of a regular $n$-gon, and
\begin{equation}\label{eq:unit}
    r\abs{e_i-e_{i+1}}=2r\cos(\pi/(2n))=1 .
\end{equation}

The types $\sigma\in\{0,1,2,3,4\}$ have the following exact parameters.
\begin{center}
    \begin{tabular}{c|rrr}
        $\sigma$ & $b_\sigma$ & $a_\sigma$ & $j_\sigma$\\
        \hline
        $1$ & $0.20$ & $0.505$ & $0.06$\\
        $2$ & $0.35$ & $0.505$ & $0.06$\\
        $3$ & $-0.20$ & $0.505$ & $-0.06$\\
        $4$ & $-0.35$ & $0.505$ & $-0.06$\\
        $0$ & $0$ & $0.580$ & $0$
    \end{tabular}
\end{center}
For $0\le t\le1/(10n)$ we define points of $\R^4=\R^2\times\R\times\R$ by $p=(0,0,0,h)$ and
\begin{equation}\label{eq:points}
    \begin{aligned}
        q_{i,\sigma}&=-ra_\sigma e_i+\frac{j_\sigma}{2r\sin\theta}e_i^\perp,\qquad
        \rho_{i,\sigma}(t)=re_i+t^2q_{i,\sigma},\\
        w_{i,\sigma}(t)&=h-\sqrt{1-\abs{\rho_{i,\sigma}(t)}^2-b_\sigma^2t^2},\\
        x_{i,\sigma}(t)&=\bigl(\rho_{i,\sigma}(t),\,b_\sigma t,\,w_{i,\sigma}(t)\bigr).
    \end{aligned}
\end{equation}
Then $\abs{x_{i,\sigma}(t)-p}=1$ whenever the root is defined.

\begin{lemma}\label{lem:bounds}
    The points \eqref{eq:points} are well defined, and
    $$
        \abs{\rho_{i,\sigma}(t)}\le r,\qquad -\tfrac15t^2\le w_{i,\sigma}(t)\le0,\qquad \bigl|(t^2q_{i,\sigma},w_{i,\sigma}(t))\bigr|\le\tfrac n{10}t^2 .
    $$
    They lie in the ball of radius $R$ centered at $o=(0,0,0,h-R)$, which also contains $p$.
\end{lemma}

\begin{proof}
    Since $\sin\theta=\sin(\pi/n)\ge2/n$ and $2r\ge1$, we get $\abs{q_{i,\sigma}}^2\le0.3^2+(0.03n)^2\le n^2/400$.
    Hence $t^2\abs{q_{i,\sigma}}^2\le1/40000$ and
    $$
        \abs{\rho_{i,\sigma}(t)}^2+b_\sigma^2t^2-r^2=t^2\bigl(b_\sigma^2-2r^2a_\sigma+t^2\abs{q_{i,\sigma}}^2\bigr)\le0,
    $$
    because $b_\sigma^2-2r^2a_\sigma\le b_\sigma^2-a_\sigma/2\le-0.13$.
    Thus the root in \eqref{eq:points} is at least $h$, so $w_{i,\sigma}(t)\le0$, and
    $$
        -w_{i,\sigma}(t)\le\frac{2r^2a_\sigma t^2}{2h}\le\frac{t^2}5 .
    $$
    The last bound in the lemma follows from $n^2/400+1/25\le n^2/100$.
    Finally, $2Rh=1$ gives
    $$
        \abs{x_{i,\sigma}(t)-o}^2=1+2R(w_{i,\sigma}(t)-h)+R^2=R^2+2Rw_{i,\sigma}(t)\le R^2,
    $$
    and $\abs{p-o}=R$.
\end{proof}

\begin{lemma}\label{lem:near}
    Let $0\le t,t'\le1/(10n)$.
    For neighboring positions,
    \begin{equation}\label{eq:identity}
        1-\abs{x_{i,\sigma}(t)-x_{i+1,\sigma'}(t')}^2=(a_\sigma+j_\sigma)t^2+(a_{\sigma'}-j_{\sigma'})t'^2-(b_\sigma t-b_{\sigma'}t')^2-E,
    \end{equation}
    where $0\le E\le(t^2+t'^2)/5000$, and the left-hand side is nonnegative.
    If $k\ne i\pm1$, including $k=i$, then
    $$
        \abs{x_{i,\sigma}(t)-x_{k,\sigma'}(t')}^2<1-\frac1{100n^2}.
    $$
\end{lemma}

\begin{proof}
    By \eqref{eq:unit} we have $r(e_i-e_{i+1})\cdot e_i=-r(e_i-e_{i+1})\cdot e_{i+1}=1/(2r)$.
    Moreover $r(e_i-e_{i+1})\cdot e_i^\perp=r(e_i-e_{i+1})\cdot e_{i+1}^\perp=-r\sin\theta$.
    Expanding the square of
    $$
        \rho_{i,\sigma}(t)-\rho_{i+1,\sigma'}(t')=r(e_i-e_{i+1})+t^2q_{i,\sigma}-t'^2q_{i+1,\sigma'}
    $$
    gives \eqref{eq:identity} with
    $$
        E=\abs{t^2q_{i,\sigma}-t'^2q_{i+1,\sigma'}}^2+\abs{w_{i,\sigma}(t)-w_{i+1,\sigma'}(t')}^2 .
    $$
    By Lemma~\ref{lem:bounds} and $t^2+t'^2\le1/(50n^2)$ we get $E\le n^2(t^2+t'^2)^2/100\le(t^2+t'^2)/5000$.
    Since $(b_\sigma t-b_{\sigma'}t')^2\le2b_\sigma^2t^2+2b_{\sigma'}^2t'^2$ and $a_\sigma\pm j_\sigma-2b_\sigma^2\ge0.2$ for every type, the right-hand side of \eqref{eq:identity} is nonnegative.

    Now let $k\ne i\pm1$.
    The angle between $e_i$ and $e_k$ is at most $\pi-3\pi/n$.
    The radial component of $\rho_{i,\sigma}(t)$ is greater than $1/4$ and the tangential one is at most $0.03nt^2$, so the angle between $\rho_{i,\sigma}(t)$ and $e_i$ is smaller than $\pi/(2n)$.
    Hence $\rho_{i,\sigma}(t)$ and $\rho_{k,\sigma'}(t')$ form an angle of at most $\pi-2\pi/n$.
    Their lengths are at most $r$, and $\cos^2(\pi/n)\ge1/2$, so
    $$
        \abs{\rho_{i,\sigma}(t)-\rho_{k,\sigma'}(t')}^2\le4r^2\cos^2(\pi/n).
    $$
    Furthermore,
    $$
        1-4r^2\cos^2\frac\pi n=\frac{\cos^2(\pi/(2n))-\cos^2(\pi/n)}{\cos^2(\pi/(2n))}\ge\sin\frac{3\pi}{2n}\,\sin\frac\pi{2n}\ge\frac3{n^2}.
    $$
    The two remaining coordinates contribute at most $(0.35)^2(t+t')^2+(t^2+t'^2)^2/25<1/(100n^2)$, which proves the last assertion.
\end{proof}

By the two lemmas, the set $Y$ consisting of $p$ and all points $x_{i,\sigma}(t)$ with $0\le t\le1/(10n)$ has diameter one and lies in $B(o,R)$.
Lemma~\ref{lem:complete} gives a body $K_n\supset Y$ of constant width one in this ball.
Since $8\cdot0.58^2<3\cdot0.95^2$, the graph $G_{0.95}(K_n)$ contains no $K_4$.
As $n\to\infty$ we have $R\to1/\sqrt3$, which gives the last sentence of Theorem~\ref{thm:near}.

For $\ell$ as in the theorem let $t=\sqrt{1-\ell^2}\le1/(10n)$ and
$$
    X=\{p,v\}\cup\{x_{i,\sigma}:i\in\Z/n,\ 1\le\sigma\le4\},\qquad x_{i,\sigma}=x_{i,\sigma}(t),\quad v=x_{0,0}(t).
$$

\begin{lemma}\label{lem:edges}
    The $4n+2$ points of $X$ are different, and the edges of $G=G_\ell(X)$ are the following.
    \begin{enumerate}
        \item[\textup{(a)}] The point $p$ is adjacent to all other points.
        \item[\textup{(b)}] The points $x_{i,\sigma}$ and $x_{i+1,\sigma'}$ with $\sigma,\sigma'\ge1$ are adjacent if and only if $\sigma\ne\sigma'$.
        \item[\textup{(c)}] Besides $p$, the neighbors of $v$ are $x_{1,1},x_{1,2},x_{-1,3},x_{-1,4}$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    By Lemma~\ref{lem:near} points at positions which are not neighboring are not adjacent.
    The angular estimate in its proof separates different positions, since the $e_i$ are at least $2\pi/n$ apart and each angular displacement is less than $\pi/(2n)$.
    Points at the same position have different third coordinates, and all points except $p$ are at distance one from $p$.
    Two points at neighboring positions are adjacent if and only if the right-hand side of \eqref{eq:identity} is at most $1-\ell^2=t^2$, that is, if $M_{\sigma\sigma'}-E/t^2\le1$ for
    $$
        M_{\sigma\sigma'}=a_\sigma+a_{\sigma'}-(b_\sigma-b_{\sigma'})^2+j_\sigma-j_{\sigma'},\qquad 0\le E/t^2\le\tfrac1{2500}.
    $$
    For $\sigma,\sigma'\ge1$ we have $M_{\sigma\sigma}=1.01$.
    If $\sigma\ne\sigma'$ and $b_\sigma,b_{\sigma'}$ have the same sign, then $M_{\sigma\sigma'}=0.9875$.
    If they have opposite signs, then $M_{\sigma\sigma'}\le1.01-0.4^2+0.12=0.97$.
    This proves (b).
    For the type $0$ we compute
    $$
        \begin{aligned}
            M_{01}=M_{30}&=0.985,&\qquad M_{02}=M_{40}&=0.9025,\\
            M_{03}=M_{10}&=1.105,&\qquad M_{04}=M_{20}&=1.0225,
        \end{aligned}
    $$
    which gives (c).
\end{proof}

\begin{remark}
    The points $x_{i,\sigma}(0)=(re_i,0,0)$ belong to $K_n$, and by \eqref{eq:unit} neighboring ones have distance one.
    Lemma~\ref{lem:bounds} gives $\abs{x_{i,\sigma}-x_{i,\sigma}(0)}^2\le(0.35)^2t^2+n^2t^4/100<(0.36t)^2$.
    So every edge of $G$ becomes a diameter of $K_n$ after moving its ends by less than $0.36\sqrt{1-\ell^2}$.
    This identifies all points at the same position, in particular the pairs $x_{1,1},x_{1,2}$ and $x_{-1,3},x_{-1,4}$ of neighbors of $v$.
    In fact, for $t>0$ the lower bound in the proof of Lemma~\ref{lem:near} is strict for neighboring positions, so $G_1(X)$ is just the star at $p$.
    In Theorem~\ref{thm:exact} all ten families of paths already consist of diameters with six fixed branch vertices.
\end{remark}

\section{Distance to the other colorings}\label{sec:recolor}

We now study the graph from Lemma~\ref{lem:edges}, first without $v$.
Let $n\ge3$ be odd and $k\ge3$.
Let $H_{n,k}$ be the graph with vertices $p$ and $x_{i,\sigma}$, where $i\in\Z/n$ and $1\le\sigma\le k$, in which $p$ is adjacent to all other vertices and $x_{i,\sigma}$ is adjacent to $x_{i\pm1,\sigma'}$ for all $\sigma'\ne\sigma$.
Thus $H_{n,k}-p$ is the direct product $C_n\times K_k$.
We call $L_i=\{x_{i,1},\dots,x_{i,k}\}$ the $i$-th \emph{layer} and $\sigma$ the \emph{type} of $x_{i,\sigma}$.
Let $c(x_{i,\sigma})=\sigma$ and $c(p)=k+1$.

\begin{proposition}\label{prop:recolor}
    The coloring $c$ of $H_{n,k}$ is frozen.
    Let $g$ be a $(k+1)$-coloring of $H_{n,k}$ that is not a renaming of $c$.
    Each layer has at most $k-1$ colors in $g$.
    For every renaming $c'$ of $c$ the number of differences on the product satisfies
    $$
        \#\{x\ne p:g(x)\ne c'(x)\}\ge
        \begin{cases}
            n+3 & \text{if }g(p)=c'(p),\\
            (3n+5)/2 & \text{if }g(p)\ne c'(p).
        \end{cases}
    $$
    Both bounds are sharp.
\end{proposition}

\begin{proof}
    For $1\le\sigma<\sigma'\le k$ each vertex of color $\sigma$ or $\sigma'$ has exactly one neighbor of the other color in each of the two neighboring layers.
    Going from layer to layer in one direction, we change the type in each step.
    Because $n$ is odd, we return to the initial vertex after $2n$ steps, having visited all vertices of these two types.
    So the two classes induce a cycle of length $2n$.
    The classes $\sigma$ and $k+1$ induce a star with center $p$.
    Hence $c$ is frozen.

    Suppose that some layer $L_i$ has $k$ colors in $g$.
    They are all the colors different from $g(p)$.
    The vertex $x_{i+1,\sigma}$ is adjacent to $p$ and to all vertices of $L_i$ except $x_{i,\sigma}$, so $g(x_{i+1,\sigma})=g(x_{i,\sigma})$.
    Going around the cycle we see that $g$ is a renaming of $c$.
    This proves the assertion on the number of colors in a layer.

    Apply the inverse of the permutation defining $c'$ to both colorings, so that $c'=c$.
    To put the layer colors in $\{1,\dots,k\}$, exchange the names $g(p)$ and $k+1$ throughout $g$ if they differ.
    Write $f_i(s)$ for the resulting color of $x_{i,s}$ and put
    $$
        A_i=\{s:f_i(s)\ne s\},\qquad B=\{g(p)\}\setminus\{k+1\}.
    $$
    Here $g$ denotes the coloring before this last exchange.
    The original differences in layer $i$ occur precisely at the types in $A_i\cup B$.
    Indeed, if $B=\{b\}$, type $b$ had to differ since no vertex of the product had color $b$, and the exchange preserves agreement or disagreement at every other type.

    Each $A_i$ is nonempty since a layer with all types unchanged has $k$ colors.
    If $s\in A_i$ and $t=f_i(s)$, the vertex of type $t$ in each neighboring layer is adjacent to $x_{i,s}$.
    Hence
    \begin{equation}\label{eq:next}
        s\in A_i\quad\Longrightarrow\quad f_i(s)\in A_{i-1}\cap A_{i+1}.
    \end{equation}

    Suppose first that some $A_i$ is a singleton $\{s_i\}$.
    Starting there, proceed around the cycle by setting $s_{i+1}=f_i(s_i)$.
    By \eqref{eq:next} we always have $s_i\in A_i$, so on returning to the first layer we recover the same type.
    The resulting cyclic sequence satisfies $s_i\ne s_{i+1}$.
    Applying \eqref{eq:next} at $i+1$ gives $s_{i+2}\in A_i$ as well.
    Thus
    $$
        \sum_i\abs{A_i\cup B}
        \ge \sum_i\abs{\{s_i\}\cup B}
        +\#\{i:s_{i+2}\notin\{s_i\}\cup B\}.
    $$
    Since $n$ is odd, at least three types occur, and advancing by two visits every index.
    In this order each type used is preceded at least once by a different type.
    The last term is therefore at least $3-\abs{B}$.
    For $B=\varnothing$ this gives $n+3$.
    For $B=\{b\}$ at most $(n-1)/2$ entries $s_i$ equal $b$, since consecutive entries differ.
    We obtain at least $n+(n+1)/2+2=(3n+5)/2$ changes.

    Now suppose every $A_i$ has at least two elements.
    There are at least $2n\ge n+3$ changes.
    If $B=\{b\}$, equality with $2n$ would require $A_i=\{b,t_i\}$ for every $i$.
    By \eqref{eq:next}, $t_{i-1}=f_i(b)=t_{i+1}$, so all $t_i$ coincide with a single type $t$.
    Then $f_i(t)=b$ by the same rule, and every layer interchanges $b$ and $t$ and keeps all other types.
    This contradicts the bound of $k-1$ colors in a layer.
    Thus there are at least $2n+1\ge(3n+5)/2$ changes in this case.

    To attain the bounds, first keep the color of $p$.
    Leave the types $\sigma\ge4$ unchanged and give types $1,2,3$ the colors
    \begin{equation}\label{eq:example}
        \begin{aligned}
            &(1,1,1)\text{ in }L_0,\qquad(2,2,2)\text{ in }L_1,\qquad(3,3,3)\text{ in }L_{n-1},\\
            &(1,3,3)\text{ in }L_i\text{ for even }i,\quad 2\le i\le n-3,\\
            &(1,2,2)\text{ in }L_i\text{ for odd }i,\quad 3\le i\le n-2 .
        \end{aligned}
    \end{equation}
    Among the first three types, neighboring layers either use disjoint colors or share only color $1$ at type $1$.
    This also covers $n=3$, when only the first line applies.
    There are two changed vertices in each of $L_0,L_1,L_{n-1}$ and one in each of the other $n-3$ layers.
    Now exchange the names $2$ and $k+1$ everywhere.
    This changes the color of $p$ and creates one additional difference in each of the $(n-1)/2$ layers where type $2$ had kept its color.
    The new count is $n+3+(n-1)/2=(3n+5)/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:near}}]
    By Lemma~\ref{lem:edges} we have $H=G-v=H_{n,4}$.
    The neighbors $x_{1,1},x_{1,2},x_{-1,3},x_{-1,4},p$ of $v$ have the colors $1,2,3,4,5$ in $c$, so no renaming of $c$ extends to $v$.
    A frozen coloring remains frozen after a Kempe change, and each such change exchanges two color classes.
    Since transpositions generate all permutations, this proves (i).
    Now (ii) is Proposition~\ref{prop:recolor}.
    A $5$-coloring of $G$ restricted to $H$ is not a renaming of $c$, which gives the last sentence of (ii).
    In the coloring \eqref{eq:example} with $k=4$ the neighbors of $v$ have the colors $2,2,3,4,5$, so $v$ can be given the color $1$.
    The exchange of colors $2$ and $5$ preserves this extension and contributes one further difference at $p$ in addition to the $(3n+5)/2$ on the product.
    This proves (iii).

    Each vertex $x_{i,\sigma}$ has $p$ and three neighbors in each of the two neighboring layers, and $p$ has degree $4n+1$.
    Thus $v$ is the only vertex of degree five.
    Color $C_n$ with three colors and give all vertices at position $i$, including $v$ for $i=0$, the color of $i$.
    With a fourth color for $p$ this is a $4$-coloring of $G$.
    On the other hand, for odd $n$ the vertices $x_{0,1},x_{1,2},x_{2,1},\dots,x_{n-2,2},x_{n-1,3}$ form an odd cycle, whose vertices are all adjacent to $p$.
    Hence $\chi(G)=4$.
\end{proof}

\begin{remark}
    Oddness of $n$ is essential for the three additional changes in Proposition~\ref{prop:recolor}.
    For even $n\ge4$, give types $1$ and $2$ color $1$ in even layers and color $2$ in odd layers, leaving all other colors unchanged.
    This gives exactly $n$ changes.
\end{remark}

\subsection{How many edges can be diameters?}
The following fact applies to every realization, irrespective of how close the points of a layer are to each other.
If $m\ge1$ points of a set of diameter one in $\R^4$ are all at distance one from $p$, at most $2m-2$ pairs among them are diameters.
Indeed, they lie on the unit three-sphere about $p$.
If there is a diameter among them, this is Theorem~2(1) of Kupavskii \cite{Ku2014}, since the radius is greater than $1/\sqrt2$.
Otherwise the bound is immediate.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:obstruction}}]
    The product $H-p=C_n\times K_4$ is $6$-regular on $4n$ vertices, so it has $12n$ edges.
    Suppose $t$ edges at $p$ are shorter than one.
    If $t=4n$ the first bound already holds.
    Otherwise remove their $t$ endpoints from the product.
    The remaining $4n-t$ points span at least $12n-6t$ product edges, of which at most $2(4n-t)-2$ are diameters.
    Counting also the $t$ short edges at $p$, we obtain at least
    $$
        t+\max\{0,12n-6t-2(4n-t)+2\}
        =\max\{t,4n+2-3t\}
    $$
    edges shorter than one.
    This is at least $n+1$ for integral $t$, and equals $4n+2$ at $t=0$.

    Now let $\{p\}$ be a singleton class of a frozen $5$-coloring of a diameter graph.
    Connectivity with each other class forces $p$ to be adjacent to every other vertex.
    Let the other class sizes be $m_1,\dots,m_4$ and put $m=\sum_i m_i$.
    Any two of these classes induce a connected graph, so the number of diameters among the $m$ points is at least
    $$
        \sum_{i<j}(m_i+m_j-1)=3m-6 .
    $$
    Comparing with $2m-2$ gives $m\le4$.
    All five classes are therefore singletons, and connectivity gives $K_5$.
\end{proof}

\section{What a critical graph gives}\label{sec:critical}

In both examples there is a $5$-coloring of the whole graph.
We now use the assumption that there is none.
A graph is \emph{$4$-critical} if it has chromatic number four and all its proper subgraphs are $3$-colorable.

\begin{proposition}\label{prop:critical}
    Let $v$ be a vertex of degree five in a finite graph $G$ which is not $5$-colorable, and let $c$ be a $5$-coloring of $H=G-v$.
    Let the neighbors $y_1,\dots,y_5$ of $v$ be numbered so that $c(y_i)=i$.
    For each pair $i\ne j$ there are an induced path $P$ in $H$ from $y_i$ to $y_j$ with colors alternating between $i$ and $j$, and a set $U$ of vertices of $H$ disjoint from $P$, such that
    \begin{enumerate}
        \item[\textup{(i)}] $U$ contains the three other color classes and $G[U]$ is $3$-colorable;
        \item[\textup{(ii)}] for each vertex $z$ of $P$ and for $z=v$ there is a $4$-critical graph $F_z\subseteq G[U\cup\{z\}]$ containing $z$;
        \item[\textup{(iii)}] in each $3$-coloring of $G[U]$ all three colors occur among the neighbors of $z$ in $F_z$.
    \end{enumerate}
\end{proposition}

\begin{proof}
    The neighbors of $v$ have different colors, for otherwise $c$ extends to $v$.
    Let $U$ be a maximal set of vertices of $H$ that contains the color classes other than $i,j$ and induces a $3$-colorable graph.
    The set $W$ of the remaining vertices of $H$ has only the colors $i$ and $j$ in $c$.
    Any $3$-coloring of $G[U]$ with the other three colors can be combined with $c$ on $W$ to a $5$-coloring of $H$.

    If $y_i$ or $y_j$ belonged to $U$, then in the combined coloring four neighbors of $v$ would have only three colors, and a color would be left for $v$.
    So $y_i,y_j\in W$.
    They belong to the same component of $G[W]$, since otherwise we could exchange $i$ and $j$ in one component and again color $v$.
    Let $P$ be a shortest path between them in $G[W]$.
    It is induced.

    For $z\in W$ the graph $G[U\cup\{z\}]$ is not $3$-colorable by the maximality of $U$.
    The same is true for $z=v$, because a $3$-coloring of $G[U\cup\{v\}]$ and the colors $i,j$ on $W$ would give a $5$-coloring of $G$.
    As $G[U]$ is $3$-colorable, the chromatic number of $G[U\cup\{z\}]$ is four, and each $4$-critical subgraph $F_z$ contains $z$.
    If a color did not occur among the neighbors of $z$ in $F_z$ in some $3$-coloring of $G[U]$, we could use it for $z$ and obtain a $3$-coloring of $F_z$.
\end{proof}

The path can have length one.
For a fixed $c$ the ten paths are edge-disjoint, but they may have common inner vertices, and $U$ may depend on the pair.
The graph in Theorem~\ref{thm:exact} contains no $4$-critical subgraph at all.
In Theorem~\ref{thm:near} the conclusion holds for more than half of the pairs although $G$ is $4$-colorable.

\begin{proposition}\label{prop:wheels}
    Let $G,v,c$ be the graph, vertex and coloring constructed in the proof of Theorem~\textup{\ref{thm:near}}, and let $1\le i<j\le4$.
    The conclusion of Proposition~\textup{\ref{prop:critical}} holds for the colors $i,j$ with $U$ equal to the union of the three other color classes of $c$, and each $F_z$ can be chosen as an odd wheel with center $p$.
    For a pair containing the color of $p$ there is no $U$ with the properties \textup{(i)} and \textup{(ii)}.
\end{proposition}

\begin{proof}
    Let $\{\gamma,\delta\}=\{1,2,3,4\}\setminus\{i,j\}$.
    The classes $i$ and $j$ induce a connected graph, and we take for $P$ a shortest path in it.
    The classes $\gamma$ and $\delta$ induce a cycle $C$ of length $2n$, so $G[U]$ is an even wheel and is $3$-colorable.
    Let $z=v$ or let $z$ be any vertex of color $i$ or $j$.
    Then $z$ has neighbors of both colors $\gamma$ and $\delta$ on $C$, by Lemma~\ref{lem:edges}.
    Among all paths in $C$ joining a neighbor of $z$ of color $\gamma$ to a neighbor of $z$ of color $\delta$, choose one of minimum length.
    Its length is odd, it is induced, and it contains no other neighbors of $z$.
    Together with $z$ it forms an induced odd cycle, and $p$ is adjacent to all its vertices.
    Thus we have an odd wheel, which is $4$-critical.
    Property (iii) follows from (ii) as in the previous proof.

    If $p$ is one of the ends of $P$, then $p\notin U$ and $F_v\subseteq G-p$.
    But $G-p$ is $3$-colorable, as shown in the proof of Theorem~\ref{thm:near}.
\end{proof}

The four pairs in the last statement show what is still missing in our example.
Does there exist a body $K\subset\R^4$ of constant width one and a fixed $0<\lambda<1$ such that $G_\lambda(K)$ is $K_4$-free and, for $\ell<1$ arbitrarily close to one, $K$ contains a finite set $X$ with the following property?
In $G_\ell(X)$ there is a vertex $v$ of degree five and a single $5$-coloring of $G_\ell(X)-v$ giving distinct colors to its neighbors and satisfying the conclusion of Proposition~\ref{prop:critical} for all ten pairs.
A negative answer would exclude such degree-five vertices in minimal obstructions to $5$-colorability in each such body for all sufficiently high thresholds.

\section{Verification}

For $n=11$ and the thresholds $\ell=0.99999$ and $\ell=\sqrt{1-1/12100}$ the graph $G$ was also computed from the coordinates \eqref{eq:points} in interval arithmetic with outward rounding, for all $1035$ pairs of points.
The same was done for the $126$ points of Theorem~\ref{thm:exact} with $k=6$, $\tau=1/20$ and $\ell=0.99999$.
For both graphs on these points we tested every single Kempe change, the sequence of two changes and the extension at distance seven.
For $k=3,4$ and $n=3,5,7,9,11$, dynamic programming over all layer colorings gave the two minima in Proposition~\ref{prop:recolor} for every choice of the color at $p$.
For $k=4$ we also required extendibility to $v$ and obtained the same minima on the product.
These computations are not used in the proofs.

In the ancillary Lean file, \texttt{KempeLayers.cone\_bound} proves both lower bounds in Proposition~\ref{prop:recolor} for all odd $n\ge3$, allowing every reference permutation and every color at $p$.
It counts changes only on the product.
The constructions attaining equality, Kempe connectivity, the geometric arguments and Section~\ref{sec:critical} are outside the formalization.

\end{document}